\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P17},pdfsubject={DOI: 10.5281/zenodo.23355715},pdfkeywords={CF Dependence, P17, 10.5281/zenodo.23355715}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Law}{\mathcal L}
\newcommand{\CM}{\mathrm{CM}}

\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\erfc}{erfc}
\title{Transport distance to joint mixability and quantitative characteristic-function gaps}
\author{Alexandr Martinevski\\
\small Independent Researcher, Lithuania\\
\small \href{mailto:math@a-martinevski.com}{\texttt{math@a-martinevski.com}}\\
\small ORCID: \href{https://orcid.org/0009-0000-4230-4414}{0009-0000-4230-4414}}
\date{13 October 2026}
\begin{document}
\maketitle
\noindent\small\textbf{Zenodo DOI:} \href{https://doi.org/10.5281/zenodo.23355715}{10.5281/zenodo.23355715}\normalsize\par\smallskip
\begin{abstract}
A constant-sum coupling is an exact compatibility condition on marginal
laws. We measure its failure by the least possible $L^p$ residual of a
weighted sum with the individual marginal means fixed. This residual admits an exact projection identity with the set of
jointly mixable marginal tuples in a product Wasserstein metric, extending
a variance-stability inequality already known in the $L^2$ setting. For identical
nonnegative marginals, the mean-preserving positive-support projection
is also exact in $W_1$. A classical dependent-rounding example yields an exact discrete
residual, while smooth perturbations give explicit lower bounds even
when a support--mean test is inconclusive. We then transfer this distance to a quantitative gap
below the fixed-marginal characteristic-function profile. The transfer
requires specified frequency isolation, strong Fourier log-concavity,
and a quadratic phase margin; the coefficient is given by scalar data
that do not involve the unknown coupling optimum. These conditions hold
for Gaussian marginals in every dimension at least three. A half-normal
tail integral supplies an explicit positive lower bound for the Gaussian
gap. The result is a quantitative obstruction, not a computation of the
exact Gaussian extremum or an optimal stability constant.
\end{abstract}

\section{A compatibility condition and its quantitative price}\label{sec:intro}
A family of marginals is jointly mixable when its coordinates can be
coupled so that their sum is constant. The dependence can be completely
arbitrary; independence is not part of this definition. If the means
exist, the constant is fixed by them. Complete mixability is the case of
identical marginals. These are established objects in the theory of
prescribed distributions; see \cite{PWW,WangSurvey,KoikeLinWang}.

This paper asks two related questions. How far must the marginals move
before a constant sum becomes feasible? Once this distance is positive,
can it force a \emph{quantitative} loss in an oscillatory extremal
problem? The first question is about a convex residual cost. The second
requires additional phase and frequency control, and does not follow
from the mere absence of a constant-sum construction.

Write $\mathcal P_p(\R)$ for probability laws with finite $p$th moment,
$1\le p<\infty$, and use the usual one-dimensional Wasserstein distance
\[
 W_p(\mu,\nu)=\inf_{X\sim\mu,\,Y\sim\nu}\|X-Y\|_{L^p}.
\]
The coupling in this infimum is unrestricted. Our product metric will
use an independently specified $\ell^q$ norm; $p$ and $q$ have different
roles.

The first main result, Theorem~\ref{thm:projection}, identifies exactly
the least weighted-sum residual with distance to the compatible set,
including arbitrary signs of the weights and the endpoint product norms.
Its proof corrects the residual by a rank-one map. The homogeneous
version is especially simple:
\[
 J_{d,p}(\mu)=d\,\dist_{W_p}(\mu,\CM_{d,m}^{\R}),
\]
where $J_{d,p}$ is the least norm of $\sum_iX_i-dm$ and the target laws
have mean $m$. At $p=1$, a separate positive map gives the same equality
with a nonnegative target when $\mu$ is nonnegative.

The second main result, Theorem~\ref{thm:gap}, concerns the
characteristic-function defect at a fixed symmetric marginal $F$.
The qualitative phase theorem in \cite{P02} relates attainment of its
scalar upper profile to complete mixability of $|X|$. Here we prove,
under explicit scalar margin hypotheses,
\[
 \kappa_d(F)-K_d(F)\ge c_{F,d}
 \left(\frac{J_{d,1}(\Law(|X|))}{\E|X|}\right)^2.
\]
The constant is expressed through the known marginal profile, Fourier
curvature, and cosine contact, not through $K_d(F)$. The Gaussian case
is verified in Section~\ref{sec:gaussian} using the phase inequalities
proved in \cite[Appendix~C]{P02} and a new quantitative assembly of their
margins.

The mixability literature already connects constant-sum couplings with
convex minimization and multimarginal transport. In particular,
\cite{KoikeLinWang} studies quadratic transport costs under uncertainty
on subsets of coordinates, whereas \cite{Detecting} develops a numerical
mixability-detection procedure based on rearrangements and the decay of
residual variance. Specifically, Theorem~2.2 of Puccetti--Wang \cite{Detecting}
already proves, for bounded marginals, a $W_2$-stability estimate
for the minimal standard deviation of their sum. Taking the comparison
tuple jointly mixable yields one inequality of our projection identity
when $p=2$, $q=1$ and $a_i=1$; the opposite inequality follows by
an elementary rank-one correction. We therefore do not claim this
variance--Wasserstein mechanism as new. Our exact formulation covers
general $p$, signed weights, all product exponents $q$, and attainment;
its proof is included to make the subsequent Fourier transfer explicit.
The substantive application is the quantitative oscillatory CF gap.
The elementary Bernoulli rounding argument below is included for its exact
transport interpretation, not as a new rounding principle.

The problem here also differs from stability of universal extremizers:
\cite{P13} varies a joint complex law and measures distance to a phase
orbit. Here the target is a set of real marginal laws. Neither its
metric nor its stability exponent can be imported by analogy.

\section{The least residual is an exact transport distance}\label{sec:transport}
Let $d\ge2$, $\mu_i\in\mathcal P_p(\R)$, and
$m_i=\int x\,\dd\mu_i(x)$. Fix $a\in\R^d\setminus\{0\}$ and define
\begin{equation}\label{eq:residual}
 J_{a,p}(\boldsymbol\mu)=
 \inf_{X_i\sim\mu_i}\left\|\sum_{i=1}^d a_i(X_i-m_i)\right\|_{L^p}.
\end{equation}
Let $\mathcal M_{a,\boldsymbol m}$ consist of all tuples
$\boldsymbol\nu\in\mathcal P_p(\R)^d$ with individual means $m_i$
admitting a coupling $Y$ for which $\sum_i a_i(Y_i-m_i)=0$ almost surely.
This set is nonempty, since it contains the tuple of point masses at
$m_i$.

A scalar residual can be removed by subtracting a fixed multiple of it
from each coordinate. The norm-dual choice of these multiples is also
optimal for the product transport distance.
\begin{theorem}[Exact weighted projection]\label{thm:projection}
For $1\le q\le\infty$, with conjugate exponent $q^*$,
\begin{equation}\label{eq:projection}
 \boxed{\quad J_{a,p}(\boldsymbol\mu)
 =\|a\|_{\ell^{q^*}}
 \inf_{\boldsymbol\nu\in\mathcal M_{a,\boldsymbol m}}
 \left\|\bigl(W_p(\mu_i,\nu_i)\bigr)_{i=1}^d\right\|_{\ell^q}.\quad}
\end{equation}
Both infima are attained. No uniqueness of a minimizing coupling or a
nearest tuple is asserted.
\end{theorem}
\begin{proof}
The set of couplings with marginals $\mu_i$ is tight and weakly closed.
The nonnegative continuous cost $|\sum_i a_i(x_i-m_i)|^p$ is lower
semicontinuous under integration. Its infimum is finite by Minkowski's
inequality, so a minimizing coupling $X$ exists.

Choose $v\in\R^d$ with
\begin{equation}\label{eq:dualvector}
 a\cdot v=1,\qquad \|v\|_{\ell^q}=\|a\|_{\ell^{q^*}}^{-1}.
\end{equation}
This is equality in finite-dimensional norm duality. For $1<q<\infty$
one may use
$v_i=\operatorname{sign}(a_i)|a_i|^{q^*-1}/\|a\|_{q^*}^{q^*}$.
For $q=1$, use one coordinate with maximum $|a_i|$; for $q=\infty$,
use $v_i=\operatorname{sign}(a_i)/\|a\|_1$, with $v_i=0$ if $a_i=0$.
Put
\[
 S=\sum_i a_i(X_i-m_i),\qquad Y_i=X_i-v_iS.
\]
Then $\E S=0$, $\E Y_i=m_i$, each $Y_i$ has a finite $p$th moment,
and $\sum_i a_i(Y_i-m_i)=0$. Thus $\nu_i=\Law(Y_i)$ form an admissible
tuple and
\[
 W_p(\mu_i,\nu_i)\le |v_i|\|S\|_p.
\]
This proves that the right-hand infimum in \eqref{eq:projection} is at
most $J_{a,p}/\|a\|_{q^*}$.

Conversely, take a constant-sum coupling $Y_i\sim\nu_i$ for an
admissible tuple. Disintegrate optimal one-dimensional transport
couplings from $\nu_i$ to $\mu_i$ and, conditionally on $Y$, sample the
other coordinates. This gluing gives $X_i\sim\mu_i$ with
$\|X_i-Y_i\|_p=W_p(\mu_i,\nu_i)$. Hence
\[
 J_{a,p}\le\left\|\sum_i a_i(X_i-Y_i)\right\|_p
 \le\sum_i|a_i|W_p(\mu_i,\nu_i)
 \le\|a\|_{q^*}\left\|(W_p(\mu_i,\nu_i))_i\right\|_q.
\]
Taking the infimum proves equality. Applied to the tuple constructed
from the minimizing $X$, the reverse inequality also proves that this
tuple is a nearest one. Disintegration and gluing here are the standard
transport constructions; see \cite[Chapters~1 and~6]{Villani}.
\end{proof}

For one marginal $\mu$ of mean $m$, abbreviate
$J_{d,p}(\mu)=J_{\boldsymbol1,p}(\mu,\ldots,\mu)$ and let
$\CM^{\R}_{d,m}$ be the $d$-completely mixable laws in $\mathcal P_p(\R)$
with mean $m$. A superscript $+$ additionally requires support in
$[0,\infty)$.
\begin{corollary}[Homogeneous projection and stability]\label{cor:homogeneous}
For $\mu\in\mathcal P_p(\R)$,
\begin{equation}\label{eq:homogeneous}
 J_{d,p}(\mu)=d\,\dist_{W_p}(\mu,\CM^{\R}_{d,m}),
\end{equation}
and the distance is attained. If $\mu$ is nonnegative, then
\begin{equation}\label{eq:positive}
 J_{d,1}(\mu)=d\,\dist_{W_1}(\mu,\CM^+_{d,m}),
\end{equation}
also with attainment. For two laws of the same mean,
\begin{equation}\label{eq:lipschitz}
 |J_{d,p}(\mu)-J_{d,p}(\nu)|\le dW_p(\mu,\nu).
\end{equation}
For different means the right side $2dW_p(\mu,\nu)$ is sufficient.
\end{corollary}
\begin{proof}
Randomly permute a minimizing coupling of $\mu$ to make it exchangeable;
the sum and its residual are unchanged. Set
$Y_i=X_i-(\sum_jX_j-dm)/d$. The $Y_i$ have a common law of mean $m$
and sum $dm$, and the coupling cost for each coordinate is at most
$J_{d,p}/d$. Gluing as in Theorem~\ref{thm:projection} proves the reverse
inequality and attainment.

For \eqref{eq:positive}, if $m=0$ then $\mu=\delta_0$. Otherwise start
with an exchangeable minimizing nonnegative coupling, write
$T=\sum_jX_j$, and put
\[
 Y_i=\begin{cases}(dm/T)X_i,&T>0,\\ m,&T=0.\end{cases}
\]
The target is exchangeable, nonnegative, bounded by $dm$, and has sum
$dm$, hence common mean $m$. Pointwise,
$\sum_i|X_i-Y_i|=|T-dm|$. Exchangeability therefore gives
$W_1(\mu,\Law(Y_i))\le J_{d,1}/d$. The reverse follows from the same
gluing argument. This radial correction controls the sum of absolute
costs; no positive-support assertion for $p>1$ is inferred from it.

Finally, glue coordinatewise transport pairs to a minimizing coupling
of either law and apply Minkowski. With equal means the total extra
cost is at most $dW_p$; with unequal means add
$d|m_\mu-m_\nu|\le dW_p$ and interchange the two laws.
\end{proof}

\section{Exact arithmetic obstructions and their persistence}\label{sec:obstructions}
The distance identity becomes useful when the residual can be bounded
without solving a continuous transport problem. The first example
comes from the mismatch between an integer-valued sum and its mean.
\begin{proposition}[A Bernoulli residual]\label{prop:bernoulli}
Let $Y_i=A_i+bB_i$, where $b>0$, $A_i\in\R$, and
$B_i\sim\operatorname{Bernoulli}(\rho_i)$ with $0\le\rho_i\le1$.
Write $\sum_i\rho_i=k+\theta$, $k\in\mathbb Z$, $0\le\theta<1$.
For every $1\le p<\infty$,
\begin{equation}\label{eq:bernoulli}
 \inf\left\|\sum_i(Y_i-\E Y_i)\right\|_p
 =b\bigl((1-\theta)\theta^p+\theta(1-\theta)^p\bigr)^{1/p}.
\end{equation}
The infimum is attained with $\sum_iB_i\in\{k,k+1\}$.
\end{proposition}
\begin{proof}
For the integer $N=\sum_iB_i$ with mean $s=k+\theta$, the affine line
through $(k,|k-s|^p)$ and $(k+1,|k+1-s|^p)$ lies below
$(j,|j-s|^p)$ for every integer $j$. This follows from the monotonicity
of secant slopes of the convex function $|u-s|^p$. Taking expectations
gives the lower bound.

For attainment, the polytope
\[
 \{z\in[0,1]^d:k\le\textstyle\sum_i z_i\le k+1\}
\]
has only integral vertices. If two coordinates are fractional, they
can be perturbed oppositely. If exactly one is fractional, an active
integer sum constraint is impossible, and that coordinate can be
perturbed alone. Thus any vertex is a $0/1$ vector with $k$ or $k+1$
ones. Express $(\rho_i)$ as a convex combination of these vertices
and select one at random. This preserves every marginal and gives
$\Prob(N=k+1)=\theta$. The offsets $A_i$ cancel and multiplication by
$b$ gives \eqref{eq:bernoulli}. This is classical dependent-rounding
geometry of a hypersimplex \cite{Srinivasan2001,Gandhi2006,WangWangEND};
the argument establishes the exact residual used here without
enumerating its vertices and makes no priority claim for rounding.
\end{proof}

For example, let $d=3$ and $Y=1/10+\operatorname{Bernoulli}(2/5)$.
Then $\E Y=1/2$, $\operatorname{ess\,sup}Y=11/10<3\E Y$, but
\[
 J_{3,1}(\Law(Y))=8/25,\qquad
 \dist_{W_1}(\Law(Y),\CM^+_{3,1/2})=8/75.
\]
Add an independent centered $C^\infty$ noise $Z_\varepsilon$ supported
on $[-\varepsilon,\varepsilon]$, $0<\varepsilon<1/10$. Then the new
law is nonnegative, has the same mean and a smooth compactly supported
density, but
\begin{equation}\label{eq:smooth}
 J_{3,1}(\Law(Y+Z_\varepsilon))\ge8/25-3\varepsilon>0.
\end{equation}
Its upper support endpoint remains less than $3\E Y$. Thus this simple
support--mean restriction is not sufficient. The density here has two
separated bumps; it is not claimed to be monotone or strictly positive
throughout the interval between them. This does not contradict the
monotone-density criteria reviewed in \cite[Section~2.2]{WangSurvey}.

An unbounded nonnegative marginal has a different, tail-based
obstruction. Its proof will also supply the Gaussian application.
\begin{lemma}[Excess-tail obstruction]\label{lem:tail}
If $Y\ge0$, $\E Y=m<\infty$, and $d\ge2$, then
\begin{equation}\label{eq:tail}
 J_{d,1}(\Law(Y))\ge2d\,\E(Y-dm)_+
 =2d\int_{dm}^\infty\Prob(Y>u)\dd u.
\end{equation}
\end{lemma}
\begin{proof}
For every nonnegative coupling with $T=\sum_iY_i$,
\[
 (T-dm)_+\ge\sum_i(Y_i-dm)_+.
\]
Indeed, if the right side has $r\ge1$ positive terms, then
$T-dm$ is at least their sum plus $(r-1)dm$; when there are none the
inequality is trivial. Since $\E(T-dm)=0$,
$\E|T-dm|=2\E(T-dm)_+$. Take expectations and then the infimum.
The tail integral follows by Tonelli.
\end{proof}

\section{From a transport obstruction to a Fourier gap}\label{sec:gap}
The next result needs more than nonmixability. An almost maximizing
Fourier configuration must first be confined to the correct frequency
lobe and phase contact. We state these requirements in scalar form so
that none can be hidden in the unknown coupling optimum.

\subsection{Normalization and checkable scalar margins}
Let $F$ be symmetric, $X\sim F$, $m=\E|X|\in(0,\infty)$, and put
\[
 Z=X/m,\qquad \mu=\Law(|Z|),\qquad \psi(u)=\E e^{iuZ}.
\]
Thus $\E|Z|=1$. Define
\begin{align}
 K_d(F)&=\sup_{Z_i\sim\Law(Z),\,w\in\R^d}
 \left|\E e^{i\sum_iw_iZ_i}-\prod_i\psi(w_i)\right|,\label{eq:K}\\
 P(x)&=\psi(x/d)^d,\qquad G(x)=P(x)-\cos x,\qquad
 \kappa=\max_{0\le x\le\pi}G(x).\label{eq:scalar}
\end{align}
Scaling does not change $K_d$. Let $a_0\in(\pi/2,\pi)$ be the cosine
contact $\cos a_0+a_0\sin a_0=1$, equivalently
$\tan(a_0/2)=a_0$, and let
\[
 h_x(\beta)=x\E(\beta/x-|Z|)_+,\qquad x>0,\quad\beta\ge0.
\]
For $c(x)=\max\{x,a_0\}$ and $0<x\le\pi$, set
\begin{equation}\label{eq:envelope}
 \mathcal B(x,\beta)=\min\left\{
 1+P(x)\cos\beta,
 -\cos c(x)+\sin c(x)\,[x-c(x)+h_x(\beta)]+P(x)\cos\beta
 \right\},\quad 0\le\beta\le\pi.
\end{equation}
The following hypotheses involve only the given one-dimensional law
and elementary scalar optimization:
\begin{enumerate}
\item[(H1)] There is $r\in[\pi/d,\infty]$ such that on
$[0,r)$ the function $\psi$ is positive, $\log\psi\in C^2$,
and $-(\log\psi)''\ge\Lambda>0$.
If $r<\infty$, let $q_r=\sup_{|u|\ge r}|\psi(u)|$.
\item[(H2)] There is a supplied number $R_0$ such that
\[
 \kappa>R_0\ge\max\{1,G(a_0),G(\pi)\}.
\]
For finite $r$, also require $1+q_r\le R_0$. Moreover
\begin{equation}\label{eq:scalarbounds}
 \sup_{0\le\beta\le\pi}\mathcal B(x,\beta)
 \le\begin{cases}R_0,&0<x<a_0,\\
 \max\{1,G(x)\},&a_0\le x\le\pi.
 \end{cases}
\end{equation}
\item[(H3)] Define the nonempty compact contact set
\begin{equation}\label{eq:I}
 I=\{x\in[a_0,\pi]:G(x)\ge(\kappa+R_0)/2\}.
\end{equation}
There is a supplied $\alpha>0$ such that
\begin{equation}\label{eq:phasemargin}
 P(x)(1-\cos\beta)-\sin x\,h_x(|\beta|)
 \ge\alpha\beta^2,
 \qquad x\in I,\quad |\beta|\le\pi/2.
\end{equation}
\end{enumerate}
The set $I$ is nonempty: by continuity $G$ attains its maximum
$\kappa>R_0$ on $[0,\pi]$, whereas $G(a_0)$ and $G(\pi)$ are at
most $R_0$. For $0<x<a_0$, the supporting line of~\cite[Lemma~2.1]{P02} gives $G(x)\le\mathcal B(x,0)\le R_0$ by (H2), and $G(0)=0$. Thus every maximizer lies in $(a_0,\pi)$ and belongs
to $I$. The same endpoint strictness implies
$I\Subset(a_0,\pi)$. It need not be a single interval, and
no uniqueness of a scalar maximizer is assumed.
The inequalities in (H2) must be established from the marginal law,
not by defining $R_0$ through $K_d(F)$.

The cosine supporting inequality, the convex-order phase estimate,
and the scalar envelope are proved in
\cite[Lemmas~2.1--2.3]{P02}. In the present normalization, for arbitrary
couplings $S=\sum_iw_iZ_i$, $x=\sum_i|w_i|$,
\begin{equation}\label{eq:ordercited}
 \E|S-\beta|\le x+h_x(|\beta|),\qquad h_x(|\beta|)\le|\beta|.
\end{equation}
We use these results by citation. The new step is the quantitative
remainder below, followed by a bound on the actual modulus sum.

\subsection{A coercive remainder at the cosine contact}
Let $x_- =\min I$ and $x_+=\max I$. For $u\ge0$, put
\[
 Q_x(u)=\cos u-\cos x+\sin x(u-x).
\]
\begin{lemma}[An explicit uniform contact remainder]\label{lem:contact}
Set
\begin{align}
 \xi&=(a_0+x_-)/2,\qquad k_0=-\tfrac12\cos\xi>0,\notag\\
 q_0&=\min\{1-\cos x_--x_-\sin x_-,\,k_0(x_--\xi)^2\},\notag\\
 \chi_0&=\min\{q_0/x_+,\,k_0x_-,\,\tfrac12\sin x_+\}>0.
 \label{eq:chi}
\end{align}
Then for every $x\in I$ and $u\ge0$,
\begin{equation}\label{eq:pointcontact}
 Q_x(u)\ge\chi_0\frac{(u-x)^2}{u+x}.
\end{equation}
If a nonnegative random variable $U$ satisfies $\E U\le x+\pi/2$,
\begin{equation}\label{eq:contactcost}
 \E Q_x(U)\ge c_0\bigl(\E|U-x|\bigr)^2,
 \qquad c_0=\frac{\chi_0}{2x_++\pi/2}.
\end{equation}
\end{lemma}
\begin{proof}
The cosine-contact lemma of \cite{P02} gives $Q_x\ge0$, with its sole
zero at $u=x$. We quantify it using the change of curvature of cosine,
not a numerical cutoff. On $[\xi,\pi]$,
$-\cos u\ge-\cos\xi=2k_0$. Taylor's formula at $x$ therefore gives
\[
 Q_x(u)\ge k_0(u-x)^2,\qquad \xi\le u\le\pi.
\]
For $0\le u\le\xi<x$, the only interior critical point of $Q_x$ is
$\pi-x$, a maximum. Thus its minimum is at $0$ or $\xi$.
The function $Q_x(0)=1-\cos x-x\sin x$ increases for $x>a_0$, and
$Q_x(\xi)\ge k_0(x-\xi)^2$. Consequently $Q_x(u)\ge q_0$ there.
Since $(u-x)^2/(u+x)\le x\le x_+$ on this range,
\eqref{eq:pointcontact} follows with coefficient $q_0/x_+$.
On $[\xi,\pi]$, the coefficient $k_0x_-$ is sufficient.

Finally let $u=\pi+z$, $z\ge0$, and $\delta=\pi-x$.
The elementary bound $\cos u\ge-1$ yields
\[
 Q_x(u)\ge Q_x(\pi)+z\sin x
 \ge k_0\delta^2+z\sin x_+.
\]
On the other hand,
\[
 \frac{(u-x)^2}{u+x}
 =\frac{(\delta+z)^2}{\pi+x+z}
 \le\frac{\delta^2}{x_-}+2z.
\]
This proves \eqref{eq:pointcontact} with coefficient
$\min\{k_0x_-,\sin x_+/2\}$. All entries of $q_0$ are strictly
positive because $a_0<\xi<x_-\le x_+<\pi$.
Taking expectations and using Cauchy--Schwarz,
\[
 \E Q_x(U)\ge\chi_0\E\frac{(U-x)^2}{U+x}
 \ge\chi_0\frac{(\E|U-x|)^2}{\E U+x}
 \ge c_0(\E|U-x|)^2.
\]
This also handles $U=x$ without dividing by a zero distance.
\end{proof}

The larger coefficient
$\inf_{x\in I,u\ne x}(u+x)Q_x(u)/(u-x)^2$ may replace $\chi_0$.
The explicit expression above proves its positivity and avoids any
optimization over an unbounded auxiliary variable.

Define the following constants from the scalar data:
\begin{align}
 P_-&=\min_{x\in I}P(x),& M&=x_+^2,
 &B_0&=P_-\frac{1-e^{-\Lambda M/2}}{M},\label{eq:constants1}\\
 b_0&=\min\{B_0,\alpha/M\},&
 H&=\frac4{c_0}+\frac8\alpha+\frac d{b_0},\qquad
 &c_{F,d}&=\min\left\{\frac{\kappa-R_0}{8d^2},\,
                       \frac{(x_-/d)^2}{H}\right\}>0.\label{eq:constants2}
\end{align}
Their roles are respectively Fourier curvature, phase coercivity,
contact coercivity, and the cost of combining the three errors.
They are sufficient coefficients, not asserted to be optimal.

\begin{theorem}[Quantitative fixed-marginal gap]\label{thm:gap}
Let $d\ge3$ and assume (H1)--(H3). Then the global scalar profile equals
$\kappa$ in \eqref{eq:scalar}, and, for every coupling and every signed
frequency vector,
\begin{equation}\label{eq:pointwisegap}
 \kappa-\left|\E e^{i\sum_iw_iZ_i}-\prod_i\psi(w_i)\right|
 \ge c_{F,d}J_{d,1}(\mu)^2.
\end{equation}
In particular,
\begin{equation}\label{eq:gap}
 \boxed{\quad\kappa_d(F)-K_d(F)
 \ge c_{F,d}\left(\frac{J_{d,1}(\Law(|X|))}{m}\right)^2
 =c_{F,d}d^2\dist_{W_1}(\mu,\CM^+_{d,1})^2.\quad}
\end{equation}
\end{theorem}
\begin{proof}
Absorb the signs of $w_i$ into $Z_i$ using the symmetry of the marginal;
the joint law need not be symmetric. We may assume $w_i\ge0$. Write
$x=\sum_iw_i$, $S=\sum_iw_iZ_i$, $\varrho=\prod_i\psi(w_i)$,
$D=|\E e^{iS}-\varrho|$, and $J=J_{d,1}(\mu)$. The bound $J\le2d$
follows from $\mu\ge0$ and its mean one.

\emph{Localization with a quantitative reserve.}
If $r<\infty$ and some $w_i\ge r$, then
$D\le1+|\varrho|\le1+q_r\le R_0$. Otherwise $\varrho>0$ and
$\varrho\le P(x)$ by log-concavity. On the positive lobe $P$ decreases,
so $x>\pi$ implies $D\le1+P(\pi)=G(\pi)\le R_0$.
Likewise the scalar $G(x)$ cannot exceed $\kappa$ for $x>\pi$:
within the lobe use this bound, and beyond it use
$1+q_r^d\le1+q_r\le R_0$. Thus the scalar supremum is indeed
\eqref{eq:scalar}. The case $x=0$ has $D=0$.

For $0<x\le\pi$, the scalar envelope from \cite{P02} applies at the
endpoint product $P(x)$. For an actual product
$0\le\varrho\le P(x)$, convexity of $|z-u|$ as a function of real $u$
interpolates between $u=0$, whose bound is one, and $u=P(x)$.
Consequently (H2) gives $D\le R_0$ for $x<a_0$ and
$D\le\max\{1,G(x)\}$ on $[a_0,\pi]$.
If $x\notin I$, it follows that
$\kappa-D\ge(\kappa-R_0)/2$. Together with $J\le2d$, this proves
\eqref{eq:pointwisegap} with the first coefficient in
\eqref{eq:constants2}.

\emph{Three central errors.}
Let $x\in I$. Choose $\beta\in[-\pi,\pi]$ with
\[
 D=\varrho\cos\beta-\E\cos(S-\beta).
\]
If $|\beta|\ge\pi/2$, then $D\le1$ and the preceding reserve applies.
Otherwise put
\[
 U=|S-\beta|,\quad B=\E|U-x|,\quad
 \overline w=x/d,\quad V=\sum_i(w_i-\overline w)^2\le M.
\]
An exact decomposition, (H3), and \eqref{eq:ordercited} give
\begin{align}
 \kappa-D
 &=\kappa-G(x)+(P(x)-\varrho)\cos\beta
   +P(x)(1-\cos\beta)-\sin x(\E U-x)+\E Q_x(U)\notag\\
 &\ge(P(x)-\varrho)\cos\beta+\alpha\beta^2+c_0B^2.
 \label{eq:threeerrors}
\end{align}
Here Lemma~\ref{lem:contact} is applicable since
$\E U\le x+h_x(|\beta|)\le x+\pi/2$.
Strong log-concavity yields
\[
 \varrho\le P(x)e^{-\Lambda V/2},\qquad
 P(x)-\varrho\ge B_0V.
\]
The latter follows from the concavity of $1-e^{-\Lambda v/2}$ on
$[0,M]$. Because $b_0\le B_0$ and $b_0V\le\alpha$,
\[
 B_0V\cos\beta+\frac\alpha2\beta^2
 \ge b_0V(\cos\beta+\beta^2/2)\ge b_0V.
\]
Thus
\begin{equation}\label{eq:coercive}
 \kappa-D\ge b_0V+\frac\alpha2\beta^2+c_0B^2.
\end{equation}

\emph{The actual sum of moduli.}
Let $T=\sum_iw_i|Z_i|$, so $T\ge|S|$ and $\E T=x$. Then
\[
 \E|T-x|\le x-\E|S|+\E\bigl||S|-x\bigr|
 \le2\E\bigl||S|-x\bigr|\le2B+2|\beta|.
\]
Use the same coupling of the moduli to compare equal and unequal weights.
Since $\E|Z_i|=1$,
\begin{align}
 \frac xd J
 &\le\E\left|\frac xd\sum_i|Z_i|-x\right|\notag\\
 &\le\E|T-x|+\sum_i|w_i-x/d|\E|Z_i|
 \le2B+2|\beta|+\sqrt d\sqrt V.\label{eq:modulusbudget}
\end{align}
There is no need to center each modulus in this comparison; doing so
would introduce an unnecessary factor two.
Weighted Cauchy--Schwarz with \eqref{eq:coercive} now gives
\[
 (xJ/d)^2\le
 \left(4/c_0+8/\alpha+d/b_0\right)(\kappa-D)=H(\kappa-D).
\]
Since $x\ge x_-$, this proves the second coefficient in
\eqref{eq:constants2}. Taking the supremum over all couplings and
frequencies proves the first part of \eqref{eq:gap}. Scaling and
Corollary~\ref{cor:homogeneous} prove the distance identity there.
\end{proof}

The last theorem is conditional on quantitative scalar margins, not
on the unknown value of the Fourier optimum. In particular, qualitative
strictness alone does not provide its coefficient. Conversely, when
$J=0$ the right side vanishes, as it should for a mixable modulus.
Nothing in the proof asserts optimality of the quadratic exponent or
of the coefficient on a larger class of marginals.

\subsection*{Complementary upper cost at the active phase}
The quantitative theorem above proves a positive lower gap. A
separate construction makes the opposite direction transparent and
shows exactly where its scope is narrower: it requires a selected
scalar frequency and the quadratic rather than the absolute residual.
Let $J_{d,2}(\mu)$ denote the least $L^2$ norm of the centered sum.
\begin{corollary}[A conditional two-sided gap bracket]
\label{cor:residual-bracket}
Under (H1)--(H3), with scalar maximizer $x_d\in(0,\pi)$,
\[
 c_{F,d}\left(\frac{J_{d,1}(\mu)}m\right)^2
 \le\kappa_d(F)-K_d(F)
 \le\frac{x_d^2}{2d^2m^2}J_{d,2}(\mu)^2,
 \qquad\mu=\Law(|X|).
\]
No sharpness of the quadratic exponent in a varying-marginal class
is asserted without a separate realizing family.
\end{corollary}
\begin{proof}
The lower estimate is Theorem~\ref{thm:gap}. For the upper estimate,
couple $Y_j\sim\mu$ to concentrate their sum, and use the independent
common sign at equal frequency $x_d/(dm)$. Since
$\cos(x+u)\le\cos x-u\sin x+u^2/2$ and the centered sum has mean
zero, the quadratic argument in \cite[Theorem~5.1]{P02} gives the
upper bound. Both inequalities therefore concern the \emph{same}
scalar extremum, justified by (H1)--(H3).
\end{proof}

\subsection*{Computing a transport residual from a convex-order minimum}
A convex-order minimum is useful only when it is actually
\emph{attained} among admissible sums. This is not automatic for
arbitrary heterogeneous marginals; the classical work
\cite[Example~3.1]{BernardJiangWang2014} provides an obstruction.
For identical marginals with a non-increasing density, however,
\cite[Theorem~3.2 and Proposition~3.4(iii)]{BernardJiangWang2014}
constructs an attained convex-order-minimal aggregate. In particular,
the hypothesis of the next corollary holds for such marginals,
including the half-normal law. The content below is the conversion
of that classical aggregate into an explicit transport residual.
\begin{corollary}[An attainable convex-order-minimal sum]
\label{cor:convex-order-computation}
Let $\mu$ be nonnegative with finite mean $m$. Suppose there is an
actual coupling $Y_j^*\sim\mu$ whose sum $S_*=\sum_jY_j^*$
is below every other admissible sum in convex order. Then
\[
 J_{d,1}(\mu)=\E|S_*-dm|,\qquad
 \dist_{W_1}(\mu,\CM^+_{d,m})
 =\frac1d\E|S_*-dm|.
\]
If $S_*$ has an explicitly known distribution, the right side is a
one-dimensional integral. This is an application of the classical
convex-order-minimum method, not a new construction of that minimum.
\end{corollary}
\begin{proof}
Every admissible aggregate has mean $dm$.
Since $s\mapsto|s-dm|$ is convex, the assumed convex-order comparison
shows $\E|S_*-dm|\le\E|S-dm|$ for all couplings.
The defining infimum of $J_{d,1}$ is therefore attained at $S_*$.
The transport equality is Corollary~\ref{cor:homogeneous}.
\end{proof}

\section{A quantitative Gaussian application}\label{sec:gaussian}
For a normal marginal, the scalar conditions can all be verified from
known one-dimensional phase inequalities. We quote their proof from
\cite{P02}, and only perform the additional quantitative localization
and tail calculation needed here. This avoids reproducing the same
Gaussian phase estimates in two articles.

\begin{proposition}[Gaussian scalar margins]\label{prop:gaussianmargins}
Let $F=N(0,\sigma^2)$, $\sigma>0$, and $d\ge3$.
After normalization by $m=\sigma\sqrt{2/\pi}$,
\[
 \psi(u)=e^{-\pi u^2/4},\qquad \Lambda=\pi/2,\qquad
 P_d(x)=e^{-\pi x^2/(4d)}.
\]
Hypotheses (H1)--(H3) hold with $r=\infty$,
\begin{equation}\label{eq:GaussianR}
 R_0=\max\{1,G_d(a_0),G_d(\pi)\}<\kappa_d^G,
\end{equation}
and the explicit phase coefficient
\begin{align}
 U_*(x)&=\frac{\pi}{4x}
  \left(1-\frac{\pi}{24x^2}+\frac{\pi^2}{480x^4}\right),\notag\\
 R_*&=\frac{\sin a_0\,U_*(a_0)}{P_3(a_0)}<1,\qquad
 \alpha=\frac4{\pi^2}P_d(x_+)(1-R_*)>0.
 \label{eq:Gaussianalpha}
\end{align}
These data, and hence the coefficient $c_{G,d}$ in
\eqref{eq:constants2}, are independent of $\sigma$.
\end{proposition}
\begin{proof}
The Fourier formula gives (H1) directly. We use the following explicit
consequences of \cite[Lemmas~C.1--C.2 and Appendix~C]{P02}, with
$b=\sqrt\pi/2$ and $\eta=\sin a_0$:
\[
 \begin{array}{ll}
 \sup_\beta\mathcal B(x,\beta)\le1,&0<x<b,\\
 \sup_\beta\mathcal B(x,\beta)
 \le\max\{1,-1+\eta x+P_d(x)\},&b\le x\le a_0,\\
 \sup_\beta\mathcal B(x,\beta)\le\max\{1,G_d(x)\},&a_0\le x\le\pi.
 \end{array}
\]
The middle zero-phase expression increases on $[b,a_0]$ and equals
$G_d(a_0)$ at $a_0$. The same source proves strict phase absorption,
\[
 P_d(x)-\sin x\,h_x(\pi/2)>0,\qquad a_0\le x\le\pi,
\]
and monotonicity of $h_x(\beta)/(1-\cos\beta)$ for $x\ge b$ and
$0<\beta\le\pi/2$. These are actual phase inequalities, not an
inference from the qualitative conclusion $K_d<\kappa_d$.

For completeness, strict isolation of the scalar maximum follows
from its endpoint derivatives. We have
$G_d(\pi)=1+P_d(\pi)>1$ and $G_d'(\pi)<0$, so the maximum exceeds
$G_d(\pi)$. At $a_0$,
\[
 G_d'(a_0)=\sin a_0+P_d'(a_0)>0,
\]
because $\sup_{x\ge0}|P_d'(x)|=\sqrt{\pi/(2de)}<\sin a_0$ for
$d\ge3$ (the contact bounds in \cite[Appendix~C]{P02} give this
strict comparison). Hence it exceeds $G_d(a_0)$ as well.
This proves \eqref{eq:GaussianR} and (H2). In particular $I$ is a
nonempty compact subset of $(a_0,\pi)$.

For $x\in I$, monotonicity of the normalized cost implies
\[
 h_x(|\beta|)\le h_x(\pi/2)(1-\cos\beta),
 \qquad |\beta|\le\pi/2.
\]
The proof of \cite[Lemma~C.2]{P02} establishes
$h_x(\pi/2)\le U_*(x)$ and that
$\sin x\,U_*(x)/P_3(x)$ decreases on $[a_0,\pi]$, from a value
$R_*<1$. As $P_d\ge P_3$ and $P_d$ decreases,
\[
 P_d(x)-\sin x\,h_x(\pi/2)
 \ge P_d(x)(1-R_*)\ge P_d(x_+)(1-R_*).
\]
Finally $1-\cos\beta\ge4\beta^2/\pi^2$ gives (H3) with
\eqref{eq:Gaussianalpha}. At $\beta=0$ the inequality holds by
continuity, so no unverified limit of a ratio is needed.
\end{proof}

All entries in the coefficient are explicit scalar data. For example,
with the usual error function,
\begin{equation}\label{eq:gaussh}
 h_x(\beta)=\beta\,\operatorname{erf}\left(\frac\beta{\sqrt\pi x}\right)
 -x\left(1-e^{-\beta^2/(\pi x^2)}\right),\qquad \beta\ge0.
\end{equation}
Thus $I$ is determined by the scalar profile, while $\alpha$ and
$\chi_0$ have explicit endpoint expressions; none requires an
optimization over couplings. Their positivity above is analytic;
no finite numerical search is used in place of it.

\begin{corollary}[An explicit positive Gaussian gap]\label{cor:gaussiangap}
For every $d\ge3$ and every nondegenerate centered Gaussian marginal,
\begin{equation}\label{eq:gaussiangap}
 \boxed{\quad
 \kappa_d^G-K_d^G\ge4c_{G,d}d^2
 \left[e^{-d^2/\pi}-d\,\erfc(d/\sqrt\pi)\right]^2>0.
 \quad}
\end{equation}
Here $c_{G,d}$ is defined by \eqref{eq:chi}--\eqref{eq:constants2} and
\eqref{eq:GaussianR}--\eqref{eq:Gaussianalpha}.
\end{corollary}
\begin{proof}
For $Y=|N(0,\sigma^2)|$ and $m=\sigma\sqrt{2/\pi}$, direct integration
of the half-normal density gives
\[
 \E(Y-dm)_+
 =m\left[e^{-d^2/\pi}-d\,\erfc(d/\sqrt\pi)\right]>0.
\]
The strict sign follows also from the positive tail integral; it does
not rely on subtracting two rounded decimal values. Lemma~\ref{lem:tail}
and Theorem~\ref{thm:gap} give \eqref{eq:gaussiangap}.
\end{proof}

The positive tail factor also has the cancellation-free identity
\[
 e^{-d^2/\pi}-d\erfc(d/\sqrt\pi)
 =\frac{\pi e^{-d^2/\pi}}{2d^2}
 \int_0^\infty v\exp\left(-v-\frac{\pi v^2}{4d^2}\right)\dd v.
\]
It follows by writing the normalized excess integral above $d$, shifting
by $d$, and then substituting $v=2d(y-d)/\pi$.

For instance, the lower bound for $J_{d,1}/m$ at $d=3$ is the exact
positive expression
$6[e^{-9/\pi}-3\erfc(3/\sqrt\pi)]$. The tail bound can be very small
as $d$ grows. It is not asserted to capture the best dimension dependence
or the exact Gaussian optimum. Its role is to turn the known
nonattainment mechanism into a quantitatively positive bound for every
finite $d\ge3$.

\section{Scope of the quantitative conclusion}\label{sec:scope}
The transport result and the Fourier result have deliberately different
hypotheses. The former holds for arbitrary real $\mathcal P_p$ marginals,
all nonzero weight vectors, and all product norm exponents. Its
nonnegative-target version is established here only for identical
marginals in $W_1$. The Fourier result concerns a symmetric marginal
and all of its couplings and frequencies, but requires the stated
scalar isolation and phase margins. Smoothness or nonmixability alone
is not substituted for these assumptions.

The residual gives a distance to a feasible set of marginal laws. It
does not identify a unique nearest law or give a general algorithm for
its computation. The Gaussian bound is positive at every finite
$d\ge3$, but this paper makes no claim about the exact value of $K_d^G$,
the optimal coefficient, or dimension-uniform sharpness. The Bernoulli
example uses a common lattice step; arbitrary unequal steps require
separate analysis.

The universal phase-orbit stability problem of \cite{P13} and the
fixed-marginal problem considered here are not interchangeable. Nor
does a deterministic Wasserstein estimate supply a confidence bound
from data without a statistical model. The outcome here is a closed
quantitative implication: after verifiable phase isolation, a positive
transport distance from constant-sum feasibility forces a positive
Fourier gap.

\paragraph{Literature and attainability.} For identical nonnegative marginals with a non-increasing density, the hypothesis of Corollary~\ref{cor:convex-order-computation} is satisfied by the construction of Bernard--Jiang--Wang~\cite[Theorem~3.2 and Proposition~3.4(iii)]{BernardJiangWang2014}; for heterogeneous marginals, such a minimum may fail to exist~\cite[Example~3.1]{BernardJiangWang2014}.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.


\begin{thebibliography}{9}
\bibitem{P02}
A.~Martinevski, \emph{The price of prescribed marginals in
characteristic-function dependence: phase contact and complete
mixability}, companion preprint, text revision of 13 October 2026,
Section~2 and Appendix~C. \href{https://doi.org/10.5281/zenodo.23355597}{doi:10.5281/zenodo.23355597}.

\bibitem{P13}
A.~Martinevski, \emph{Sharp Wasserstein stability of a multivariate
characteristic-function defect}, companion preprint, 2026. \href{https://doi.org/10.5281/zenodo.23355678}{doi:10.5281/zenodo.23355678}.

\bibitem{PWW}
G.~Puccetti, B.~Wang and R.~Wang, Advances in complete mixability,
\emph{J. Appl. Probab.} \textbf{49} (2012), 430--440.
\href{https://doi.org/10.1239/jap/1339878796}{doi:10.1239/jap/1339878796}.

\bibitem{Detecting}
G.~Puccetti and R.~Wang, Detecting complete and joint mixability,
\emph{J. Comput. Appl. Math.} \textbf{280} (2015), 174--187,
\href{https://doi.org/10.1016/j.cam.2014.11.050}{doi:10.1016/j.cam.2014.11.050}.

\bibitem{Srinivasan2001}
A.~Srinivasan, \emph{Distributions on level-sets with applications
to approximation algorithms}, Proc. 42nd IEEE FOCS (2001).

\bibitem{Gandhi2006}
R.~Gandhi, S.~Khuller, S.~Parthasarathy and A.~Srinivasan,
\emph{Dependent rounding and its applications to approximation
algorithms}, J. ACM \textbf{53} (2006), 324--360,
\href{https://doi.org/10.1145/1147954.1147956}{doi:10.1145/1147954.1147956}.

\bibitem{WangWangEND}
B.~Wang and R.~Wang, \emph{Extreme negative dependence and risk
aggregation}, J. Multivariate Anal. \textbf{136} (2015), 12--25,
\href{https://doi.org/10.1016/j.jmva.2015.01.006}{doi:10.1016/j.jmva.2015.01.006}.

\bibitem{BernardJiangWang2014} C.~Bernard, X.~Jiang and R.~Wang, \emph{Risk aggregation with dependence uncertainty}, Insurance Math. Econom. \textbf{54} (2014), 93--108.

\bibitem{WangSurvey}
R.~Wang, Current open questions in complete mixability,
\emph{Probab. Surv.} \textbf{12} (2015), 13--32.
\href{https://arxiv.org/abs/1411.6190}{arXiv:1411.6190}.

\bibitem{KoikeLinWang}
T.~Koike, L.~Lin and R.~Wang, Joint mixability and notions of negative
dependence, Math. Oper. Res. \textbf{49} (2024), 2786--2802,
\href{https://doi.org/10.1287/moor.2022.0121}{doi:10.1287/moor.2022.0121}.

\bibitem{Villani}
C.~Villani, \emph{Optimal Transport: Old and New}, Grundlehren der
mathematischen Wissenschaften \textbf{338}, Springer, 2009,
Chapters~1 and~6. \href{https://doi.org/10.1007/978-3-540-71050-9}{doi:10.1007/978-3-540-71050-9}.
\end{thebibliography}
\end{document}